\documentclass[preprint,11pt,a4paper]{elsarticle}

\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs,tikz}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Tianhang Lu},pdftitle={The Optimal Competitive Ratio of Online Matching with Stochastic Rewards}}

\journal{Theoretical Computer Science}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{property}[theorem]{Property}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathop{\rm Pr}}
\newcommand{\ALG}{\mathrm{ALG}}
\newcommand{\OPT}{\mathrm{OPT}}
\newcommand{\CR}{\mathcal R}
\newcommand{\live}{\mathcal L}
\newcommand{\topset}{\mathcal T}
\newcommand{\PhiAll}{\mathcal P}
\newcommand{\hist}{\mathcal H}
\newcommand{\Poi}{\operatorname{Pois}}
\newcommand{\Bin}{\operatorname{Bin}}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\stba}{\textsc{Stochastic Balance}}
\newcommand{\pos}[1]{\left[#1\right]_+}
\newcommand{\sect}[1]{Section~\ref{#1}}
\newcommand{\app}[1]{\ref{#1}}
\begin{document}
\begin{frontmatter}

\title{The Optimal Competitive Ratio of\\Online Matching with Stochastic Rewards}

\author{Tianhang Lu}
\address{\normalfont\small
  School of Mathematical Sciences, Ocean University of China, Qingdao, China\\[3pt]
  E-mail: \href{mailto:lutianhang@stu.ouc.edu.cn}{lutianhang@stu.ouc.edu.cn}}

\begin{abstract}
In online matching with stochastic rewards, an assignment succeeds with a given probability, and a failed assignment leaves the offline vertex available for subsequent requests.
We determine the optimal competitive ratio for unweighted graphs when all edges have the same success probability $p$ and $p$ tends to zero.
Against the fractional budgeted allocation benchmark of Mehta and Panigrahi, the limiting ratio is approximately $0.584$.
We obtain the upper bound by stopping a random sequence of nested neighborhoods and then giving each remaining vertex its own requests.
For the converse, we fix an arbitrary distribution on inputs and use the conditional distribution of the remaining offline allocation to assign priorities.
The main difficulty is that a success at one vertex changes the attempts made at other vertices.
We bound this effect by moving a single success earlier in the execution and counting the additional attempts it can cause.
A finite minimax argument gives a randomized online algorithm, with no efficiency guarantee.
\end{abstract}


\end{frontmatter}

\section{Introduction}\label{sec:intro}
An advertiser is interested in receiving one click.
Suppose that each impression shown to the advertiser results in a click independently with probability $p$.
Suppose for the moment that $1/p$ is an integer. The sum of the click probabilities of $1/p$ impressions is one.
Nevertheless, even if we show all of them to this advertiser until the first click, the probability of success is only $1-(1-p)^{1/p}$.
As $p$ tends to zero this probability approaches $1-1/e$.

There is a second reason why we might lose some of the value of an allocation.
An impression may be suitable for several advertisers and we have to choose one of them without knowing which advertisers will be eligible for subsequent impressions.
By itself this difficulty also leads to a competitive ratio of $1-1/e$, by the classical result of Karp, Vazirani, and Vazirani~\cite{kvv}.
How much do we lose when both difficulties are present?

Mehta and Panigrahi~\cite{mp} introduced \emph{Online Matching with Stochastic Rewards} and showed that the two difficulties together give a strictly smaller ratio.
In their model we are given the offline vertices $U$ of a bipartite graph $G=(U\cup V,E)$.
The vertices of $V$ arrive one at a time, each revealing its neighbors on arrival.
We can assign an arriving vertex to one available neighbor or discard it.
We immediately learn whether the assignment succeeds.
On a success we receive one unit of reward and the chosen neighbor becomes unavailable.
On a failure the neighbor remains available, but the arriving vertex leaves in either case.
We consider the case in which every assignment succeeds independently with the same known probability $p$.

\subsection{The benchmark and our result}
We use the fractional benchmark of~\cite{mp}.
An assignment of a fraction $X_{iv}$ of $v$ to $i$ contributes $pX_{iv}$ units of \emph{load} to $i$.
Each offline vertex can receive at most one unit of useful load.
Writing $N_v$ for the neighborhood of $v$, we have
\begin{equation}\label{lp}
\begin{aligned}
\OPT(G,p)=\max\quad &p\sum_{iv\in E}X_{iv}\\
\text{subject to}\quad &\sum_{i\in N_v}X_{iv}\le 1 &&(v\in V),\\
&p\sum_{v:\,iv\in E}X_{iv}\le 1 &&(i\in U),\\
&X_{iv}\ge0 &&(iv\in E).
\end{aligned}
\end{equation}
Indeed, any excess load can be discarded without decreasing the capped objective in~\cite{mp}.
Conversely, setting $X_{iv}$ to the probability that an algorithm attempts $iv$ gives a feasible solution.
The load on $i$ equals its probability of success, since the events that the different attempts succeed at $i$ are disjoint.
Thus the optimum of~\eqref{lp} upper bounds the expected reward of any such algorithm, even one that knows the graph in advance.

The graph and its arrival order are fixed before any random choices are made.
An algorithm knows $p$ and $U$, and may use all the outcomes it has observed.
For each $p$, let
$$
\CR(p)=\sup_{\mathcal A}\inf_{G:\,\OPT(G,p)>0}
\frac{\E[\ALG_{\mathcal A}(G,p)]}{\OPT(G,p)} .
$$
The infimum ranges over all finite ordered graphs, of arbitrary size.
In particular, the graph may depend on $p$.
Set
$$
c=1-e^{-1},\qquad a=\frac{1-c}{c},\qquad
\Gamma=1-ce^{a-1}.
$$

\begin{theorem}\label{thm:main}
For unweighted online matching with unit capacities and equal success probabilities,
$$
\lim_{p\downarrow0}\CR(p)=\Gamma\approx 0.584 .
$$
\end{theorem}

We also determine the order of the first correction.
For all sufficiently small $p$, $\CR(p)=\Gamma+\Theta(p)$.
Our bounds hold without any integrality assumption on $1/p$.
The algorithm proving the lower bound may use a distribution on a very large set of decision trees.

\subsection{Our techniques}
Consider a sequence of requests in which each request can be assigned to any offline vertex still in the graph.
Every so often a uniformly random vertex disappears from all future neighborhoods.
An assignment made now may save us from losing a vertex about to disappear.
But the same assignment may use up the only neighbor of a later request.
We make the latter possibility explicit by terminating the deletions and giving each remaining vertex a separate block of requests.
Optimizing the time at which to switch gives the constant in Theorem~\ref{thm:main}.

To see the problem faced by an algorithm, consider two available neighbors with the same number of past failures.
One may have many opportunities to succeed later, while the other may be about to disappear.
For a given distribution on graphs we can distinguish the two by estimating how much of an optimal allocation will still be assigned to each after this request.
The estimate we use is a function of the entire conditional distribution of this quantity.
We first give an algorithm for each distribution on graphs.
Minimax then produces a single randomized algorithm for all graphs on the given offline set.

The main step in the analysis concerns a single request.
The optimal allocation, averaged over the possible continuations, can split this request among many neighbors.
Our algorithm chooses just one of the available neighbors.
We have to show that the expected value of this choice pays for the change in potential at \emph{all} the neighbors.
For this purpose we compare two runs on the same graph in which an offline vertex succeeds at different times.
The other vertices can receive additional attempts, but the total number of these attempts is bounded by the number saved at the first vertex.
This comparison allows us to work with the joint distribution of the available neighbors.

\subsection{Related work}
Two classical allocation problems help explain the role of $p$.
In online $b$-matching, the \textsc{Balance} algorithm of Kalyanasundaram and Pruhs~\cite{kp} chooses a neighbor with the fewest assignments.
With equal capacities its competitive ratio tends to $1-1/e$ as $b$ grows.
In AdWords, Mehta et al.~\cite{msvv} obtained the same guarantee in the limit of small bids.
Buchbinder, Jain, and Naor~\cite{bjn} gave a primal-dual analysis for AdWords, and Devanur, Jain, and Kleinberg~\cite{djk} showed how to use dual constraints in expectation to analyze \textsc{Ranking}.

In~\eqref{lp} the bid on each edge is $p$ and the budget is one.
The distinction appears on the very first assignment.
It uses $p$ units of the fractional budget, whereas a successful attempt exhausts the advertiser's entire capacity.
Albers and Schubert~\cite{as} showed that with stochastic rewards \stba{} achieves $1-1/e$ in the limit of large capacities.
Here we keep the capacity equal to one even as the bids vanish.

For equal and vanishing probabilities, Mehta and Panigrahi~\cite{mp} gave a guarantee of $(1+e^{-2})/2$ for \stba, which chooses an available neighbor with the fewest previous failures.
They also gave an upper bound of $0.621$ for randomized algorithms.
Mehta, Waggoner, and Zadimoghaddam~\cite{mwz} obtained $0.534$ when the probabilities vanish but may differ.
Using a configuration linear program, Huang and Zhang~\cite{hz} proved guarantees of $0.572$ for unequal and $0.576$ for equal vanishing probabilities.
Xu~\cite{xu} bounds the best certificate within a specified gain-sharing analysis of the vertex-weighted algorithm. Rounding the endpoints outward to three decimal places gives $[0.580,0.581]$.
The upper endpoint limits that analysis.
The upper bounds of $0.597$ and $0.594$ of Zhang et al.~\cite{rl,dima} apply to arbitrary online algorithms.

There are two distinctions relevant to these comparisons.
For equal probabilities, the configuration benchmark with value $\min\{p|S|,1\}$ for a set $S$ assigned to one vertex has the same limiting ratio as~\eqref{lp}.
In fact a configuration of weight $w$ can be distributed uniformly over its edges with fraction $w\min\{1,1/(p|S|)\}$ on each edge for $S\ne\varnothing$.
This gives the same value in~\eqref{lp}, and the singleton-group instances in \sect{sec:hard} attain full value in both programs.

A stochastic offline benchmark credits only the successes of an offline policy.
In the single-advertiser example, this benchmark tends to $1-1/e$ while~\eqref{lp} has value one.
For such a stochastic benchmark, Goyal and Udwani~\cite{gu} generalized the perturbed greedy algorithm of Aggarwal et al.~\cite{agkm} and obtained $1-1/e$ when edge probabilities factor into vertex parameters.
Huang et al.~\cite{config} gave a stochastic configuration LP and analyzed \stba{} against it.
For arbitrary probabilities, Udwani~\cite{ud} obtained $0.591$ in the unweighted case against an adaptive offline policy.

We first give the upper bound in \sect{sec:hard}.
In \sect{sec:game} we reduce the algorithmic guarantee to a property of priorities for a single request.
\sect{sec:pot} gives the potential that leads to these priorities.
Sections~\ref{sec:replay} and~\ref{sec:det} establish the property by a coupling and a deterministic inequality, respectively.

\section{An upper bound for randomized algorithms}\label{sec:hard}
We start with the nested neighborhoods used in the upper bounds of~\cite{kvv,mp}.
We stop when a prescribed fraction of the offline vertices remain.
The advantage of this construction is that we can compute exactly the probability that a success in the first part deprives us of a chance to succeed in the second part.

\begin{theorem}\label{thm:upper}
Let $B=\lceil1/p\rceil$ and $C=1-(1-p)^B$.
For $0<p<1$,
$$
\CR(p)\le 1-C\exp(1/C-2).
$$
\end{theorem}

\begin{proof}
Partition the offline vertices into $n$ groups of $b$ vertices each.
Draw a uniform random ordering of the groups and keep it hidden.
For $r=n,n-1,\ldots,m+1$, present a block of $\lceil b/p\rceil$ vertices adjacent to every vertex in the $r$ groups that remain.
After the block, remove the next group in the ordering.
Removal affects only the neighborhoods of future requests and is independent of the outcomes.
Finally, for each of the $mb$ remaining vertices present $B$ requests adjacent only to that vertex.
All request labels are arrival indices.
Figure~\ref{fig:hard} shows the construction for $b=1$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=.64cm,y=.48cm,font=\small]
\fill[black!6] (-.5,-.5) rectangle (3.5,6.5);
\fill[black!11] (3.5,-.5) rectangle (6.5,6.5);
\foreach \x in {0,...,6}{
  \pgfmathtruncatemacro{\idx}{\x+1}
  \node[above] at (\x,6.53) {$\idx$};
  \node[left] at (-.55,6-\x) {$u_{\idx}$};
  \filldraw[fill=black] (\x-.12,6-\x-.13) rectangle ++(.24,.26);
}
\foreach \x in {0,...,3}{
 \pgfmathtruncatemacro{\low}{\x+1}
 \foreach \y in {\low,...,6}{\draw[thin] (\x,6-\y) circle (1.15pt);}
}
\draw (3.5,-.5)--(3.5,6.5);
\node at (1.5,-1.15) {Shared};
\node at (5,-1.15) {Private};
\node[anchor=west] at (7,6.2) {Blocks in arrival order};
\draw[->] (7.2,5.3)--(11.8,5.3);
\draw (7.4,3.65) circle (1.15pt);
\node[right] at (7.8,3.65) {Eligible};
\fill (7.28,2.27) rectangle ++(.24,.26);
\node[right] at (7.8,2.4) {Assigned by $\OPT$};
\node[align=left,anchor=west] at (7.1,.15) {$n=7$, $m=3$\\$B$ requests per block};
\end{tikzpicture}
\caption{Neighborhoods in the hidden order for singleton groups.}
\label{fig:hard}
\end{figure}

The offline solution assigns each shared block to the group removed immediately afterwards, and each private block to its only neighbor.
The former allocation can be made fractionally by distributing the requests evenly.
Thus $\OPT=nb$.
For $b=1$, both kinds of blocks have size $B$. Assigning each block as a single configuration to its designated vertex gives value $n$ in the configuration program as well.

Fix any algorithm, and let $s_r$ be the expected number of successes in the shared block with $r$ groups.
We have $s_r\le p\lceil b/p\rceil\le b+p$, even if the algorithm discards some requests.
Conditional on the history through the end of the block and the groups already removed, the final $m$ groups form a uniform subset of the $r$ current groups.
Consequently, the expected number of successes in this block belonging to the final groups is $ms_r/r$.
No vertex succeeds twice.
Since a private block succeeds with probability at most $C$ if its neighbor is still available, we get
$$
\begin{aligned}
\E\ALG&\le Cmb+\sum_{r=m+1}^n(1-Cm/r)s_r\\
&\le Cmb+(b+p)\bigg(n-m-Cm\sum_{r=m+1}^n\frac1r\bigg).
\end{aligned}
$$
Each coefficient in the sum is nonnegative.
Some fixed ordering does at most as well for the algorithm as this average.

Divide by $nb$, let $b,n$ tend to infinity and let $m/n$ tend to $x\in(0,1]$.
The bound becomes
$$
f_C(x)=1-x+Cx(1+\log x).
$$
Since $f_C'(x)=-1+C(2+\log x)$ and $C\ge c$, the minimum occurs at $x=\exp(1/C-2)$.
This proves the theorem.
For the configuration program keep $b=1$ and let $m/n\to e^{a-1}$. The same estimate with $b+p=1+p$ gives the upper bound $\Gamma$ as $n\to\infty$ and then $p\downarrow0$.
\end{proof}

Since $C=c+O(p)$ we obtain $\CR(p)\le\Gamma+O(p)$.
The proof also explains the choice of the constant $a$.
In the limit the fraction of available vertices in the last groups under the substitution $s_r=b$ is $1+\log x$.
At the minimizing $x$ this fraction tends to $a$.
In the next section the same number determines where the priority rule changes form.

\section{An algorithm for each input distribution}\label{sec:game}
We will prove a guarantee for every fixed offline set $U$.
Given $U$ and $p$, one can compute a distribution over deterministic online policies by solving a finite game.
The policy used at run time is sampled from this distribution before the first request.
It uses the observed neighborhoods and outcomes to decide which vertex to try.

The game is large, but for the analysis it suffices to describe how to respond to any given distribution on inputs.
This response will have access to the distribution and will assign a score to each available neighbor.
The purpose of the score is to measure how much of the reward can be used to pay for the current request after allowing for a possible loss of future opportunities.

We first describe the game and the information available to a response.
We then give the score and state the property of available neighbors that suffices to prove the bound.

\subsection{The finite game}
For each nonempty $S\subseteq U$, keep only the first $\lceil |S|/p\rceil$ requests whose neighborhood is exactly $S$.
Ignore empty neighborhoods.
This filter can be applied online.
To see why the optimum is unchanged, sum the fractions assigned by an optimal solution to each $i\in S$ over all requests of this type.
Their sum over $i$ is at most $|S|/p$.
If any requests were removed, distribute each vertex's total equally over the retained requests of this type.
Each retained request receives total fraction at most one, and the load on every offline vertex is unchanged.
Conversely a solution on the retained requests extends by zero.

Pad the retained sequence at the end with empty requests up to the common horizon
$$
T=\sum_{\varnothing\ne S\subseteq U}\lceil |S|/p\rceil .
$$
Neither filtering nor padding requires advance knowledge of the length of the input.
The rows of the game are deterministic causal decision trees, the columns are filtered inputs, and the payoff is
\begin{equation}\label{payoff}
\E_{\rm trials}\ALG(G,p)-\gamma\,\OPT(G,p).
\end{equation}
A tree specifies an action for every history up to length $T$.
The expectation in~\eqref{payoff} uses independent trials on the assignments made by that tree.
By von Neumann's minimax theorem~\cite{vn}, if for each distribution on columns some row has nonnegative average payoff, there is a single mixture of rows with nonnegative payoff on every column.
Equivalently one can find the mixture by maximizing the worst expected payoff subject to one constraint per column.
For rational $p$ one may maximize the minimum ratio directly, omitting zero-value columns.
The game construction places no polynomial bound on the running time.

For the rest of the algorithmic analysis we take $0<p\le 1/200$.
Fix a distribution on columns, and fix an optimal fractional allocation $X(G)$ for each column.
At the arrival of $v$, let $\hist_v$ denote the revealed graph prefix including $N_v$.
For each offline vertex $i$, write
$$
R_i=p\sum_{w\ge v}X_{iw},\qquad R_i'=R_i-pX_{iv},
$$
where nonedges have allocation zero.
Both variables lie in $[0,1]$.
Write $\mu_i,\mu_i'$ for their conditional laws given $\hist_v$, and $x_i=\E[X_{iv}\mid\hist_v]$.
In particular, $\sum_i x_i\le1$.
Given the graph prefix, earlier choices and outcomes are functions of independent trial bits and the prefix.
They give no further information about the suffix.
Thus all three quantities are fixed when we vary the trial outcomes for this prefix.
On prefixes of probability zero, we may specify the response arbitrarily.

\subsection{Priorities and the change of regime}
Suppose an offline vertex has been tried $j$ times.
Put $q=1-p$ and $y_j=q^j$.
This is the probability of failing $j$ prescribed trials.
The number of attempts actually made is random, and conditioning on it need not give this failure probability.

To motivate the rule, suppose that a fraction $y$ of a large collection of vertices is still available.
Giving each vertex a private block of unit load yields about $cy$ successes per original vertex.
If instead we first go through shared blocks until a fraction $x$ of the groups remain, the calculation of \sect{sec:hard} suggests the expression
$$
1-x+cx(y+\log x),\qquad e^{-y}\le x\le1.
$$
Minimizing over $x$ gives $cy$ for $y\le a$ and $1-ce^{a-y}$ for $y>a$.
The derivative of the latter expression equals one minus its value.
This calculation motivates the following discrete recursion, which we verify directly for arbitrary graphs.

Set
$$
c_p=1-q^{1/p},\quad a_p=\frac{1-c_p}{c_p},\quad
J=\min\{j:y_j\le a_p\}.
$$
Define $D_j,\rho_j$ for $j\ge0$ by
\begin{equation}\label{sequence}
\begin{array}{lll}
D_j=c_p y_j,& \rho_j=c_p,& j\ge J,\\[2pt]
D_j=\dfrac{D_{j+1}+p y_j}{1+p y_j},&
\rho_j=1-D_j,&j<J .
\end{array}
\end{equation}
The first line is the linear part of the rule.
The second line was chosen so that on both parts we have
\begin{equation}\label{difference}
D_j-D_{j+1}=p y_j\rho_j.
\end{equation}
Thus a single attempt, which reduces $y_j$ by $p y_j$, will have exactly the change in value required in the analysis.

For a law $\mu$ on $[0,1]$ let $s_\mu(t)=\Prob_{R\sim\mu}(R\ge t)$.
Our priority at level $j$ is
\begin{equation}\label{score}
H_j(\mu)=\exp\left(\int_0^1\log(1-\rho_j s_\mu(t))\dd t\right).
\end{equation}
For example, if $R$ is certainly $r$, this score is $(1-\rho_j)^r$.
If $R$ is one with probability $r$ and zero otherwise, the score is $1-\rho_j r$.
The two laws have the same mean but give different priorities.
The geometric average in~\eqref{score} lets us bound the proportional change in priority when a request is removed from the remaining allocation.

\begin{figure}[htbp]
\hrule\smallskip
{\small\noindent\textsc{Response} for a fixed distribution on inputs\par
\smallskip
\noindent Initially all vertices are available and all $j_i=0$.
Fix a tie order on $U$.
For each arriving request $v$ do the following.\par
\smallskip
\noindent 1.\enspace Restrict the distribution to the observed graph prefix and renormalize.
For each $i\in N_v$, compute the distribution $\mu'_i$ of its load \emph{strictly after} $v$ in the fixed allocations.\par
\smallskip
\noindent 2.\enspace If no neighbor is available, discard $v$ and proceed to the next request.
Otherwise attempt an available neighbor maximizing $H_{j_i}(\mu'_i)$, breaking ties in the fixed order.\par
\smallskip
\noindent 3.\enspace Increment the chosen vertex's counter.
Remove it from the available set if the attempt succeeds.\par}
\smallskip\hrule
\caption{A deterministic response in the finite game.}
\label{fig:alg}
\end{figure}

Figure~\ref{fig:alg} specifies the response.
All conditional laws have finite support.
For example, the integral in~\eqref{score} is a sum over the intervals between successive values in this support.
Only the response in the minimax proof uses the distribution on inputs.
After selecting the mixture of trees, the online algorithm uses no prior.

\newpage
\subsection{The guarantee}
The following is the algorithmic part of our result.
\begin{theorem}\label{thm:alg}
For $0<p\le 1/200$, a randomized online algorithm achieves competitive ratio at least
$$
D_0=1-\frac{1-c_p y_J}{\prod_{j=0}^{J-1}(1+p y_j)} .
$$
\end{theorem}

The product follows by solving~\eqref{sequence}.
In \app{app:rate} we show that
\begin{equation}\label{expansion}
D_0=\Gamma+\left(\frac{ae^{a-1}}{2e}
 -\frac{(1-\Gamma)(1-a^2)}4\right)p+O(p^2).
\end{equation}
The coefficient of $p$ is approximately $0.002$.
Thus Theorems~\ref{thm:upper} and~\ref{thm:alg} imply Theorem~\ref{thm:main} and the asserted order of the correction.

We next state the comparison needed for Theorem~\ref{thm:alg}.
Write
\begin{equation}\label{charge}
\begin{gathered}
A=-\log a_p,\quad t_j=\min\{-\log y_j,A\},\\
r_j=e^{t_j},\qquad \lambda_j=\rho_j/(1-\rho_j),\\
b_j(x)=\frac{r_j}{\lambda_j}\frac{1-(1+\lambda_j x)^{-p}}p.
\end{gathered}
\end{equation}
The function $b_j$ will describe the cost of removing an expected fraction $x$ of the current request from the offline allocation.
We use $I_i$ for the indicator that $i$ is available before the request, and $\live$ for its set of available neighbors.
When subscripting by a vertex $i$, we abbreviate $H_{j_i}(\mu_i')$, $b_{j_i}$, $t_{j_i}$, $r_{j_i}$ and $\lambda_{j_i}$ by $H_i,b_i,t_i,r_i$ and $\lambda_i$, respectively.

\begin{property}[Joint availability]\label{prop:joint}
Fix a graph prefix of positive probability through the current request.
For any fixed nonnegative $x_i$ on its neighbors with $\sum_i x_i\le1$, the response satisfies
\begin{equation}\label{joint}
\E\sum_{i\in\live}H_i b_i(x_i)\ \le\
\E\max_{i\in\live} H_i .
\end{equation}
The expectations are over earlier trials and the empty maximum is zero.
\end{property}

This comparison cannot in general be proved separately for each outcome of the earlier trials.
For example, take two available neighbors at levels at least $J$, with equal scores and $x_i=1/2$.
The ratio of the two sides before taking expectations tends to $2\log(1+(e-1)/2)>1$.
We will show how to use the executions in which one of these vertices has already succeeded.

\section{Paying for a request}\label{sec:pot}
We prove Theorem~\ref{thm:alg} assuming Property~\ref{prop:joint}.
At each arrival we first reveal the neighborhood, then deduct the load assigned to the request by the offline solution, and finally make the online attempt.
Revealing the neighborhood can only increase the expected potential.
The other two operations give the two sides of~\eqref{joint}.

\subsection{The potential}
We record some elementary facts about~\eqref{sequence}.
The sequence $\rho_j$ is nondecreasing and satisfies
\begin{equation}\label{basic}
(1+y_j)\rho_j\le1,\qquad D_j\le c_p y_j.
\end{equation}
Indeed, at $j=J-1$ write $y=y_j$ and $\Delta=y-a_p$.
Then $0<\Delta\le py$ and
\begin{equation}\label{cross}
\rho_j=c_p\left(1-\frac{\Delta}{1+py}\right).
\end{equation}
This is at most $c_p$ and at most $1/(1+y)$, since $1+py\le1+y$ and $c_p(1+a_p)=1$.
For earlier levels $\rho_j=\rho_{j+1}/(1+p y_j)$, so the first inequality follows by backward induction from $(1+py)(1+qy)\ge1+y$.
It holds directly for $j\ge J$.
Summing~\eqref{difference} from $j$ onwards gives the second inequality.

For residual load identically one we would like an available vertex to contribute $D_j/y_j$ to the potential.
For load zero it should contribute zero.
Since $H_j$ takes the values $1-\rho_j$ and $1$ in these cases, define
\begin{equation}\label{pot}
\Phi_j(\mu)=\frac{D_j}{\rho_j}(1-H_j(\mu)),\qquad
\PhiAll=\sum_{i\in U}\frac{I_i}{y_{j_i}}\Phi_{j_i}(\mu_i).
\end{equation}
At each of the three operations the law in~\eqref{pot} is the conditional law of the load still to be deducted.
In particular, just before the online attempt we use $\mu_i'$.

The geometric mean of a positive function on $[0,1]$ is concave in the function.
For completeness, divide each of two functions by its geometric mean.
Any convex combination of the resulting functions has geometric mean at least one, by concavity of the logarithm.
Taking the new weights proportional to the original weights times the respective geometric means proves the assertion.
Consequently $H_j(\mu)$ is concave in $\mu$, and $\Phi_j(\mu)$ is convex.
The average posterior law after revealing the neighborhood is the law before the revelation.
Since $I_i$ and $j_i$ are unchanged, the expected potential cannot decrease.

By the arithmetic-geometric mean inequality,
$$
H_j(\mu)\le 1-\rho_j\int_0^1 s_\mu(t)\dd t
=1-\rho_j\E_\mu R.
$$
It follows that the initial potential is at least $D_0\E\OPT$.
The final potential is zero since the remaining loads are zero.

\subsection{Deducting the offline allocation}
Fix one vertex and suppress its index.
Let $Q(u)$ be the length of $\{t\in[0,1]:s_\mu(t)\ge u\}$, and define $Q'(u)$ in the same way for $\mu'$.
Under the conditional distribution on inputs, $0\le R-R'\le p$ and $\E(R-R')=px$.
In particular $s_\mu(t+p)\le s_{\mu'}(t)\le s_\mu(t)$ for $t>0$, so
$$
0\le Q-Q'\le p,\qquad \int_0^1(Q-Q')\dd u=px.
$$
These statements hold also for discrete distributions.
Writing $-\log(1-\rho_j s)$ as the integral of $\rho_j/(1-\rho_j u)$ from $0$ to $s$, and interchanging the integrals, gives
$$
\begin{aligned}
\log\frac{H_j(\mu')}{H_j(\mu)}
 &=\int_0^1\frac{\rho_j(Q(u)-Q'(u))}{1-\rho_j u}\dd u\\
 &\le p\int_{1-x}^1\frac{\rho_j}{1-\rho_j u}\dd u\\
 &=p\log(1+\lambda_j x).
\end{aligned}
$$
The weight is increasing, so placing all the difference at density $p$ on the last interval of length $x$ maximizes the integral.
Now $D_j/(\rho_j y_j)=r_j/\lambda_j$ on both parts of~\eqref{sequence}.
Subtracting the two potentials, we obtain
\begin{equation}\label{deduct}
\frac{\Phi_j(\mu)-\Phi_j(\mu')}{y_j}
\le p H_j(\mu') b_j(x).
\end{equation}
This explains why the response uses the distribution \emph{after} deducting the load.
The multiplier in~\eqref{deduct} is exactly the score used in the choice.

\subsection{Making the assignment}
For fixed $\mu'$ regard the geometric mean in~\eqref{score} as a function $H(\rho)$.
It is concave in $\rho$ and $H(0)=1$.
Hence $(1-H(\rho))/\rho$ is nondecreasing.
Using $\rho_{j+1}\ge\rho_j$ in~\eqref{pot} gives
$$
\begin{aligned}
\Phi_j(\mu')-\Phi_{j+1}(\mu')
&\le (D_j-D_{j+1})\frac{1-H_j(\mu')}{\rho_j}\\
&=p y_j(1-H_j(\mu')).
\end{aligned}
$$
On a success the vertex leaves, and on a failure its contribution becomes $\Phi_{j+1}(\mu')/y_{j+1}$.
Since $y_{j+1}=qy_j$, the conditional expected reward plus the change in potential is at least
$$
p+\frac{\Phi_{j+1}(\mu')-\Phi_j(\mu')}{y_j}
\ \ge\ p H_j(\mu').
$$

\begin{proof}[Proof of Theorem~\ref{thm:alg} assuming Property~\ref{prop:joint}]
Fix the graph prefix.
The cost in~\eqref{deduct}, summed over the available neighbors, is at most $p\sum_{i\in\live}H_i b_i(x_i)$.
The assignment gives at least $p\max_{i\in\live}H_i$ in expectation, including the potential change.
Both quantities are zero if $\live$ is empty.
The conditional means $x_i$ satisfy the hypotheses of Property~\ref{prop:joint}.
Taking expectations over past trials therefore pays for the deduction.
Including the revelation and summing over requests yields $\E\ALG\ge D_0\E\OPT$.
This provides the required response for every distribution in~\eqref{payoff} with $\gamma=D_0$.
\end{proof}

\section{Comparing the available neighbors}\label{sec:replay}
In this section we keep the graph prefix fixed.
This fixes the score function of every vertex at each preceding request, although the argument of this function, the number of attempts, is random.
We will use this distinction to compare two executions.

Consider a neighbor $i$ of the current request.
If $i$ has received many attempts and is still available, its cost in~\eqref{joint} can be large compared with $H_i x_i$.
We charge part of this cost to runs in which $i$ has already succeeded.
There is a difficulty with charging to the maximum score. If $i$ is the unique maximizer, its removal can reduce the maximum to the second highest score, however small that score may be.
Instead we set aside an amount $F$ from the maximum to pay for the terms proportional to $x_i$. We will use the balance to pay for the vertices with score above $F$.

\subsection{An average of the largest scores}
Let $M=\max_{i\in\live} H_i$ and define
\begin{equation}\label{mean}
F=\max_{S\subseteq\live}\frac{\sum_{i\in S}H_i}{|S|+1}.
\end{equation}
For a nonempty available set, $F>0$.
The extra one in the denominator gives the identity
$$
\sum_{i\in\live}(H_i-F)_+=F.
$$
Indeed, $\sum_{i\in S}(H_i-F)\le F$ for every $S$ with equality for a maximizing set, and the largest sum takes precisely the positive terms.
Write
$$
\begin{gathered}
\topset=\{i\in\live:H_i>F\},\quad k=|\topset|,\\
d_i=(H_i/F-1)_+,\qquad m=\max_{i\in\live}d_i .
\end{gathered}
$$
Thus $\sum_{i\in\topset}d_i=1$ and $M=(1+m)F$.
In particular, $F$ is the unique level at which the sum of the excesses equals the level itself. For $k$ equal scores $H$ we have $F=kH/(k+1)$ and $m=1/k$.
In the empty case put $F=m=0$ and take all terms multiplied by $F$ to be zero.

We use an exponential random variable $\Theta_i$ of mean one for each offline vertex, independently.
Put $h=-\log q$.
An attempt at $i$ increases its clock by $h$, and succeeds if it takes the clock past $\Theta_i$.
By memorylessness the trials have exactly the required law.
The full clock before the current request is $L_i=h j_i$.
Recall that $t_i=\min(L_i,A)$ and $r_i=e^{t_i}$.
Beyond time $A$ the score for a fixed law is constant.

For any fixed law $\mu$, comparison of the integrands in~\eqref{score} gives
\begin{equation}\label{lip}
1\ge\frac{H_{j+1}(\mu)}{H_j(\mu)}
\ge\frac{1-\rho_{j+1}}{1-\rho_j}
\ge e^{-(t_{j+1}-t_j)} .
\end{equation}
Here $t_j$ denotes the clock at level $j$.
Before the crossing, the middle ratio is $D_{j+1}/D_j=1-p y_j\lambda_j\ge q$ by~\eqref{basic}.
At $j=J-1$ it is $c_p a_p/D_j\ge a_p/y_j$.
Afterwards it equals one.
Thus an increase of $u$ in the truncated clock reduces a score by at most a fraction $1-e^{-u}\le u$.

\subsection{Moving one success earlier}
For any $i\in\live$ let
$$
n_i=|\topset\setminus\{i\}|,\qquad
C_i=\sum_{j\in\topset\setminus\{i\}}(A-t_j).
$$
Here $C_i$ is the total possible increase in the truncated clocks of the other vertices in $\topset$.
For $n\ge0$ integral and $d,m,t,C\ge0$, define
\begin{equation}\label{Z}
\begin{aligned}
Z(n,d,m,t,C)&=\int_0^t\bigg[e^u-
\sum_{\ell=0}^{n-1}\frac{u^\ell}{\ell!}\\[-2pt]
&\quad{}\cdot\left(1-\frac{d+m\ell+(1+m)\min(u,C)}
 {n+1-\ell}\right)\bigg]\dd u.
\end{aligned}
\end{equation}
The empty sum is zero.
Put $z_i=Z(n_i,d_i,m,t_i,C_i)$ if $i\in\live$ and zero otherwise.
The following lemma shows how much of $r_i F$ can be recovered when we include the runs in which $i$ is unavailable.
The error $z_i$ accounts for changes at the other vertices.

\begin{lemma}\label{lem:replay}
For each neighbor $i$ of the current request,
\begin{equation}\label{transfer}
\E[I_iF(r_i-z_i)]\le\E F .
\end{equation}
\end{lemma}

\begin{proof}
First set $\Theta_i=\infty$, leaving the other thresholds unchanged.
Call this the reference run.
Until further notice, $L_i,t_i,\topset,d_i,m,C_i$ refer to this run, and let $F_\infty$ denote its value of $F$.
Let $F_s$ denote the value obtained upon setting $\Theta_i=s$ and running the algorithm again.
The event that $i$ is available in the original experiment is precisely $\Theta_i>L_i$, up to endpoints of probability zero.
On this event the two histories coincide.
Integrating over $\Theta_i$ for fixed other thresholds gives
\begin{equation}\label{integrate}
\begin{aligned}
\E_{\Theta_i}[(1-I_i)F\mid\Theta_{-i}]
 &=e^{-L_i}\int_0^{L_i} e^u F_{L_i-u}\dd u\\
 &\ge e^{-L_i}\int_0^{t_i}e^u F_{L_i-u}\dd u .
\end{aligned}
\end{equation}

Fix $0<u<t_i$ and consider the second run with $s=L_i-u$.
The decisions agree through the attempt on which $i$ succeeds.
Thereafter each vertex other than $i$ has received at least as many attempts in the second run as in the reference run, at every point in time.
To prove this, suppose the reference run chooses $j\ne i$.
If $j$ already has more attempts in the second run, then the inequality for $j$ is preserved.
In case of equality, $j$ is available there with exactly the same score.
Every competitor available there is also available in the reference run, with score at least as large in the reference run by~\eqref{lip}.
The fixed tie order therefore makes $j$ the choice in the second run as well.
This proves the assertion by induction.

When the reference run has no available neighbor, neither does the second run.
Consequently the total number of attempts cannot increase.
The number saved at $i$ is
$$
\frac{L_i}{h}-\left\lceil\frac{L_i-u}{h}\right\rceil
=\left\lfloor\frac{u}{h}\right\rfloor.
$$
This bounds the sum of all increases at other vertices.
In particular, even a long chain of changes of assignment cannot create additional attempts beyond this number.

\begin{table}[htbp]
\centering
\caption{Moving a success at $i$ to its first attempt.}
\label{tab:example}
\medskip
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}cccc@{}}
\toprule
Request & Neighbors & Reference run & Second run\\
\midrule
1 & $\{i\}$ & $i$ fails & $i$ succeeds\\
2 & $\{i,j\}$ & $i$ fails & $j$ succeeds\\
3 & $\{j,k\}$ & $j$ succeeds & $k$ fails\\
4 & $\{i,k\}$ & $i$ fails & $k$ fails\\
\midrule
\multicolumn{2}{c}{Attempts at $(i,j,k)$}&$(3,1,0)$&$(1,1,2)$\\
\bottomrule
\end{tabular}
\end{table}

Table~\ref{tab:example} illustrates the counting argument for an order favoring $i$ over $j$ and $j$ over $k$ at the indicated choices.
The successful trial at $j$ moves from request 3 to request 2.
Only the two attempts at $k$ are extra trials.
In general, any other vertex that has succeeded in the reference run must succeed on exactly the same numbered attempt in the second run.

We now average over the other thresholds.
Condition only on the observable history $\hist_\infty$ of the reference run, consisting of its choices and trial results.
In the equivalent description with independent Bernoulli sequences at the vertices, this history fixes exactly the inspected prefixes.
The unused bits of the surviving vertices are still mutually independent.
Simulate the second run using the known prefixes, exposing a fresh bit whenever a vertex receives an attempt beyond its reference total.
These bits are independent Bernoulli trials of parameter $p$, even though the choice of the next bit depends on previous bits.
Padding with independent trials up to the bound above, the number $K$ of additional successes among $\topset\setminus\{i\}$ satisfies
$$
K\ \preceq_{\rm st}\ \Bin(\lfloor u/h\rfloor,p)
\ \preceq_{\rm st}\ \Poi(u).
$$
For the last comparison use the indicator that a Poisson variable of mean $h$ is nonzero for each trial, and add an independent Poisson variable of mean $u-h\lfloor u/h\rfloor$.

Write $n=n_i$.
If $K=\ell<n$, consider the $n-\ell$ surviving vertices of $\topset\setminus\{i\}$.
Before the changes their scores sum to at least
$$
(n+1-\ell-d_i-m\ell)F_\infty.
$$
This follows from $\sum_{\topset}d_j=1$ and holds also when $i$ is outside $\topset$.
Their truncated clocks increase in total by at most $\min(u,C_i)$.
By~\eqref{lip}, the sum of their scores decreases by at most $(1+m)F_\infty\min(u,C_i)$.
Using these vertices as a candidate set in~\eqref{mean} gives
$$
\frac{F_{L_i-u}}{F_\infty}\ge
\pos{1-\frac{d_i+m\ell+(1+m)\min(u,C_i)}{n+1-\ell}}.
$$
Extend the right hand side by zero for $\ell\ge n$.
It is nonnegative and nonincreasing in $\ell$.
We can therefore replace $K$ by $\Poi(u)$ in the lower bound on its conditional expectation.
Only after this replacement do we drop the positive part for $\ell<n$.
The factor $e^{-u}$ in the Poisson probabilities cancels $e^u$ in~\eqref{integrate}, giving
$$
\E\!\left[\int_0^{t_i}e^uF_{L_i-u}\dd u\ \middle|\ \hist_\infty\right]
\ge F_\infty(r_i-1-z_i).
$$
For $n=0$ the right side is zero.
Finally, $L_i$ is determined by $\hist_\infty$ and the probability of following this run with $i$ available is $e^{-L_i}$.
Equation~\eqref{integrate} now gives
$\E[(1-I_i)F]\ge\E[I_iF(r_i-1-z_i)]$ in the original experiment.
Adding $\E[I_iF]$ proves the lemma.
\end{proof}

\newpage
\subsection{Combining the comparisons}
To use Lemma~\ref{lem:replay}, we would like to pay the charge at $i$ out of $F(r_i-z_i)x_i$ whenever $i$ is available.
The amount left for all the excess charges is \mbox{$M-F=mF$}.
For the vertices outside $\topset$ there is a simple common bound.
Put
$$
C=\sum_{j\in\topset}(A-t_j),\qquad P=Z(k,0,m,A,C).
$$
The integrand in~\eqref{Z} is nonnegative by the exponential series, and increases weakly with $C$.
Thus for $i\in\live\setminus\topset$ we have $z_i\le P$.
Also, by $1-e^{-v}\le v$,
\begin{equation}\label{logcharge}
b_i(x)\le\frac{r_i}{\lambda_i}\log(1+\lambda_i x)\le r_i x.
\end{equation}
It follows that $(H_i/F)b_i(x_i)-(r_i-z_i)x_i\le P x_i$ at these vertices.
This leaves the following deterministic inequality.

\begin{lemma}\label{lem:det}
Let $k\ge1$, let $d_1,\ldots,d_k$ be nonnegative with sum one and put $m=\max_i d_i$.
For each $i$ take $t_i,r_i,b_i$ from any one level of~\eqref{charge}.
Let $C=\sum_i(A-t_i)$, $P=Z(k,0,m,A,C)$, and
$$
z_i=Z(k-1,d_i,m,t_i,C-A+t_i).
$$
For all $x_i\ge0$ with $\sum_i x_i\le1$,
\begin{equation}\label{det}
\begin{aligned}
P\left(1-\sum_{i=1}^k x_i\right)
+\sum_{i=1}^k\big[(1+d_i)b_i(x_i)
 -(r_i-z_i)x_i\big]\le m.
\end{aligned}
\end{equation}
\end{lemma}

\begin{proof}[Proof of Property~\ref{prop:joint}]
Apply Lemma~\ref{lem:det} to $\topset$.
Since $P\ge0$, the first term pays for all vertices of $\live\setminus\topset$.
Multiplying by $F$ gives
$$
\sum_{i\in\live}H_i b_i(x_i)\le
mF+\sum_{i\in\live}F(r_i-z_i)x_i .
$$
This holds also for an empty set.
The $x_i$ are fixed for the graph prefix, so we may multiply~\eqref{transfer} by $x_i$ and sum over all neighbors.
The expected right hand side is at most
$\E[mF]+(\sum_i x_i)\E F\le\E[(1+m)F]=\E M$.
\end{proof}

\section{Bounding the excess charges}\label{sec:det}
We prove Lemma~\ref{lem:det} in this section.
There are two competing effects in~\eqref{det}. The slope of $b_i$ at zero is $r_i$, so that a small allocation to a vertex of high score can be expensive. The strict concavity of $b_i$ limits the cost of increasing this allocation.
We will bound the excess by maximizing a logarithmic function of the allocation at each vertex.

When there are at least four high scores, a common bound on the replay losses suffices. With two or three high scores, we must account for the fact that a vertex with a large clock can suffer only a small further decrease in score when another vertex succeeds earlier.
We retain this dependence through a single quadratic term. It will allow us to bound the sum of the excesses even when separate bounds on their maxima would be too large.

\subsection{Two reductions}
Order the triples $(d_i,t_i,x_i)$ so that $d_1\ge\cdots\ge d_k$.
Then $m=d_1$, and for fixed levels and allocations both sides of~\eqref{det} are affine in $d$ by~\eqref{Z}.
Set $d_{k+1}=0$.
The vector $d$ is a convex combination, with weights $j(d_j-d_{j+1})$, of the vectors that have $1/j$ in the first $j$ positions and zero elsewhere.
Indeed the weights telescope to one, and coordinate $i$ of the combination is $\sum_{j\ge i}(d_j-d_{j+1})=d_i$.
It therefore suffices to prove~\eqref{det} for
\begin{equation}\label{extreme}
 m=1/j,\qquad d_1=\cdots=d_j=m,\qquad d_{j+1}=\cdots=d_k=0,
\end{equation}
where $1\le j\le k$ and the zero block is empty for $j=k$. It is important here that we fix the $x_i$ before taking the convex combination.

We record the elementary estimates used below. In this section put
$$
 B=0.546,\qquad b=e^{-B},\qquad a_0=1449/2500 .
$$
We have $0.579<b<0.580$, $b<a_0<a_p\le a<0.582$, and hence $A<B$.
For $0\le s\le1$ and $E_n(s)=\sum_{\ell=0}^n s^\ell/\ell!$, comparison with a geometric series gives
\begin{equation}\label{taylor}
 E_n(s)\le e^s\le E_n(s)+
 \frac{s^{n+1}}{(n+1)!}\frac1{1-s/(n+2)} .
\end{equation}
Taking $n=8$ at $s=1$ and $n=4$ at the other arguments gives
$$
\begin{gathered}
 10873/4000<e<27183/10000,\qquad
 1/a_0<e^B<3453/2000,\\
 0.625<e^{-0.470}<0.626,\qquad e^{0.421}<1.524 .
\end{gathered}
$$
Since $0\le-\log(q)/p-1\le p/(2q)\le1/398$, we have
$$
 0.632<c\le c_p\le 1-(1-1/398)/e<12661/20000 .
$$
The bounds on $a_p=1/c_p-1$ and $a=1/(e-1)$ follow.

At any level, writing $y=e^{-t_i}$, we claim that
\begin{equation}\label{scalar}
\frac{r_i}{\lambda_i}\le1+y-a_p,\qquad b_i(1)\le1 .
\end{equation}
To prove the first, note that at level $n$ with $y=\max(y_n,a_p)$,
\begin{equation}\label{rho}
\rho_n\ge c_p e^{a_p-y}.
\end{equation}
This holds with equality for $n\ge J$. At $n=J-1$ the factor in~\eqref{cross} satisfies
$1-\Delta/(1+py)\ge1/(1+\Delta)\ge e^{-\Delta}$ since $\Delta\le py$.
At earlier levels use $\rho_n=\rho_{n+1}/(1+p y_n)\ge\rho_{n+1}e^{-p y_n}$ and $p y_n=y_n-y_{n+1}$ to conclude by induction.

Since $r_i=1/y$ and $\lambda_i=\rho_n/(1-\rho_n)$, the first inequality in~\eqref{scalar} is equivalent to $\rho_n[1+y(1+y-a_p)]\ge1$. By~\eqref{rho}, it suffices to prove
$$
G(y)=c_p[1+y(1+y-a_p)]-e^{y-a_p}\ge0
$$
on $[a_p,1]$.
Here $G(a_p)=G'(a_p)=0$, $G'$ is concave, and $G'(1)\ge c(3-0.582)-e^{1-a_0}>0$.
Indeed $0.632(3-0.582)>1.524$.
This proves the first estimate.
For the second, at levels $n<J$, $D_n=1-\rho_n\ge1-c_p$.
The secant slope $(1-u^p)/(1-u)$ is nonincreasing in $u$ by concavity. Since $D_n/y_n\le c_p$, we have
$$
b_n(1)=\frac{D_n}{y_n}\frac{1-D_n^p}{p(1-D_n)}
\le c_p\frac{1-(1-c_p)^p}{p c_p}=1.
$$
For $n\ge J$ direct substitution gives equality.

Choose upper bounds $\bar P\ge P$ and $\bar z_i\ge z_i$. These substitutions can only increase the left hand side of~\eqref{det} since $\sum_i x_i\le1$. Separate out $\bar P$ and write, for one coordinate,
$$
 t=t_i,\quad y=e^{-t},\quad d=d_i,\quad w=1+d,\quad
 v=[d+y(\bar z_i-\bar P)]_+ .
$$
Let $R(t)=0.421+e^{-t}$ and $f(u)=-\log(1-u)-u$ for $0\le u<1$.
If $v<w$, then
\begin{equation}\label{coordinate}
\begin{aligned}
\sup_{x\ge0}\{w b_i(x)-(r_i-\bar z_i+\bar P)x\}
&\le \frac{r_i}{\lambda_i}\,w f(v/w)\\
&\le R(t)\,w f(v/w).
\end{aligned}
\end{equation}
Indeed, after the substitution in~\eqref{logcharge}, the resulting concave function is maximized at $x=v/(\lambda_i(w-v))$ when $v>0$. Otherwise the maximum is attained at zero.
The second inequality follows from~\eqref{scalar} and $1-a_p<0.421$. Thus our task is to bound the sum of the right sides of~\eqref{coordinate} by $m-\bar P$.
We will use two upper bounds from the series $f(u)=\sum_{\ell\ge2}u^\ell/\ell$,
\begin{equation}\label{logpoly}
\begin{aligned}
 f(u)&\le \frac{u^2}{2(1-u)}(1-u/3),\\
 f(u)&\le L(u):=\frac{u^2}2+\frac{u^3}3+\frac{u^4}{4(1-u)} .
\end{aligned}
\end{equation}
For the first inequality replace $1/\ell$ by $1/3$ for $\ell\ge3$, and for the second replace it by $1/4$ for $\ell\ge4$.

\subsection{Four or more high scores}
For $k\ge4$ we claim that
\begin{equation}\label{uniformZ}
 P\le0.400m,\qquad
 z_i\le0.400m(t_i/B)^2+Dd_i(t_i/B),
\end{equation}
where $D=0.202$ if $k=4$ and $D=0.158$ if $k\ge5$.
The different powers of $t_i$ matter. Only the loss due to $d_i$ itself can have a linear term.

To see this, replace $\min(u,C)$ in~\eqref{Z} by $u$ and integrate the exponential series. With $h_\ell(t)=t^{\ell+1}/(\ell+1)!$ and $\beta_\ell(t)=t(\ell+1)/(\ell+2)$, we obtain
\begin{equation}\label{series}
 Z(n,d,m,t,B)=
 \sum_{\ell<n} h_\ell(t)
 \frac{d+m\ell+(1+m)\beta_\ell(t)}{n+1-\ell}
 +\sum_{\ell\ge n}h_\ell(t)
\end{equation}
for $0\le t\le B$.
Use $(n,d)=(k,0)$ for $P$ and $(k-1,d_i)$ for $z_i$.
All coefficients are nonnegative. Apart from the terms multiplying $d$, every monomial has degree at least two. Thus it suffices to bound the two contributions at $B$.

Write $h_\ell=h_\ell(B)$ and $\beta_\ell=\beta_\ell(B)$.
After dividing the part independent of $d$ by $m$, the coefficient of $h_\ell$ for $\ell<n$ is at most
$$
 \frac{\ell+(k+1)\beta_\ell}{n+1-\ell},
$$
since $1/m\le k$. For $\ell=0,1,2$ this is at most
$(\ell+5\beta_\ell)/(4-\ell)$, by using the denominator $k-\ell$ and decreasing $k$ to four.
For $\ell\ge3$ the coefficient is at most $\ell+1$.
Indeed if $k\ge\ell+2$, the same argument with $k$ decreased to $\ell+2$ gives
$(\ell+(\ell+3)\beta_\ell)/2\le\ell+1$.
If $k=\ell+1$ and $\ell<n$, the denominator is two and the numerator is smaller still. For the tail $\ell\ge n$ the coefficient is $1/m\le k\le\ell+1$.
The total is therefore bounded by
$$
 \sum_{\ell=0}^2 h_\ell\frac{\ell+5\beta_\ell}{4-\ell}
 +\frac{B^4}{6(1-B/4)}<0.400 ,
$$
where the majorizing tail starts with $4h_3$ and its successive ratios are at most $B/4$.

The coefficient of $d$ for $n=k-1$ is bounded by
$\sum_{\ell\ge0} h_\ell/\max\{2,k-\ell\}$.
Isolating the first two or three terms gives, respectively,
$$
\begin{aligned}
 k=4:\quad &B/4+B^2/6+\frac{B^3}{12(1-B/4)}<0.202,\\
 k\ge5:\quad &B/5+B^2/8+B^3/18+\frac{B^4}{48(1-B/5)}<0.158 .
\end{aligned}
$$
This proves~\eqref{uniformZ}.

Use the right sides of~\eqref{uniformZ} as $\bar P,\bar z_i$. When $d_i=0$ we have $v=0$. By~\eqref{extreme}, each of the $j$ remaining vertices has $d=m$.
Put $s=t/B$. Since $te^{-t}$ increases on $[0,B]$, $ys\le b$.
Also
$$
 y(1-s^2)\ge y(1-s)\ge (y-b)/B
$$
by $1-e^{t-B}\le B-t$. It follows that
\begin{equation}\label{linearV}
 v/m\le 1+bD-(0.400/B)(y-b)
 \le V(y):=U-0.700(y-b),
\end{equation}
where $U=1.118$ for $k=4$ and $U=1.092$ for $k\ge5$.
Both bounds are positive since $0\le y-b\le0.421$ and $0.400/B>0.700$. Moreover $mV(y)<1+m=w$.

We can now bound~\eqref{coordinate} at $y=b$.
In fact $f(u)/u^2$ is nondecreasing by its series, while
$(0.421+y)V(y)^2$ is decreasing since $V(y)\le1.118<1.400(0.421+y)$.
With $u=mV(y)/w$, both factors decrease with $y$. Thus~\eqref{coordinate} is bounded by
$(0.421+b)w f(mU/w)$.
By the first bound in~\eqref{logpoly}, this is at most
$$
 \frac{1.001\,m^2 U^2}{2}
 \frac{1-mU/(3(1+m))}{1-m(U-1)} .
$$
The last fraction is at most $0.955$ if $k=4$ and at most one otherwise.
To check the two bounds, let $K$ be the proposed bound. It suffices to show
$$
 K(1+m)(1-m(U-1))-(1+m)+mU/3\ge0 .
$$
This quadratic is concave in $m$. For $(K,U)=(0.955,1.118)$ its values at $1/4$ and $1$ are positive. For $(K,U)=(1,1.092)$ its values at $0$ and $1$ are nonnegative.
These intervals suffice since $m\ge1/k$.
In both cases $1.001 K U^2/2<0.598$. Summing over the $j=1/m$ vertices and adding $\bar P$ gives a bound of $0.998m$ in~\eqref{det}.

\subsection{Two or three high scores}
We now use the capacity argument of $Z$. If the sum of the clocks is large, the same quantity can be subtracted from the estimates for $P$ and every $z_i$. This subtraction cancels in $v$ in~\eqref{coordinate} and reduces the amount $\bar P$ that we pay separately.

Increase $A$ to $B$ in the definitions of $P$ and $z_i$, keeping each $t_i$ fixed. This can only increase these quantities by~\eqref{Z}.
Put
$$
 u=\left[\sum_{i=1}^k t_i-(k-1)B\right]_+,\qquad
 \alpha=\frac{1+m}{2k}.
$$
In the integral for $z_i$ the difference between the endpoint $t_i$ and the available clock increase $\sum_{\ell\ne i}(B-t_\ell)$ has positive part $u$.
The same holds for $P$ with endpoint $B$.
Thus in every integral the cap affects precisely the last interval of length $u$.

Let $P_0$ be an upper bound on $Z(k,0,m,B,B)$, to be chosen in Table~\ref{tab:endpoints}. We may take
\begin{equation}\label{commonloss}
 \bar P=P_0-\alpha u^2,\qquad
 \bar z_i=Z(k-1,d_i,m,t_i,B)-\alpha u^2.
\end{equation}
Indeed, for $z_i$ the term $\ell=0$ alone saves
$(1+m)\int_{t_i-u}^{t_i}(s-t_i+u)\dd s/k=\alpha u^2$.
For $P$ the terms $\ell=0,1$ save
$$
 (1+m)u^2\left(\frac{1}{2(k+1)}+\frac{B/2-u/6}{k}\right)
 \ge\alpha u^2 ,
$$
since $u\le B$ and $B/3\ge1/(2(k+1))$ for $k=2,3$.

\paragraph{The cost of one coordinate}
For a vertex with $d_i=d$ define
$$
 h(t)=e^t+P_0-Z(k-1,d,m,t,B),\qquad
 X(t)=1-\frac{e^{-t}h(t)}{w}.
$$
By~\eqref{commonloss}, $v/w=[X(t)]_+$, so the cost in~\eqref{coordinate} is bounded by
$$
 G_d(t)=w R(t) f([X(t)]_+).
$$
The exponential in $h$ cancels. Integrating~\eqref{Z} gives
\begin{equation}\label{clockpoly}
 h(t)=1+P_0+
 \begin{cases}
 (1-d/2)t-(1+m)t^2/4,&k=2,\\[2pt]
 (1-d/3)t+\dfrac{4-5m-3d}{12}t^2-\dfrac{1+m}{6}t^3,&k=3.
 \end{cases}
\end{equation}

\begin{table}[htbp]
\centering
\caption{Bounds for two and three high scores. The last four columns refer to $d=m$. The constants are rational upper bounds.}
\label{tab:endpoints}
\medskip
\renewcommand{\arraystretch}{1.12}
\begin{tabular}{@{}ccccccc@{}}
\toprule
$k$ & $j$ & $P_0$ & $X(B)$ & $h''/h$ & $G_m(0)$ & $G_m(B)$\\
\midrule
2 & 1 & 0.260 & 0.600 & $-2/3$ & 0.270 & 0.670\\
2 & 2 & 0.184 & 0.430 & $-3/8$ & 0.056 & 0.202\\
3 & 1 & 0.210 & 0.590 & $-4/9$ & 0.310 & 0.640\\
3 & 2 & 0.140 & 0.402 & $0$    & 0.075 & 0.171\\
3 & 3 & 0.112 & 0.309 & $1/5$  & 0.030 & 0.082\\
\bottomrule
\end{tabular}
\end{table}

For the $P_0$ column in Table~\ref{tab:endpoints}, substitute $e^B<3453/2000$ in
$$
\begin{aligned}
 Z(2,0,m,B,B)&=e^B-1-B-B^2/2\\
 &\quad +(1+m)(B^2+B^3)/6+mB^2/4,\\
 Z(3,0,m,B,B)&=e^B-1-B-B^2/2-B^3/6\\
 &\quad +(1+m)(B^2/8+B^3/9+B^4/16)\\
 &\quad +m(B^2+B^3)/6.
\end{aligned}
$$
From~\eqref{clockpoly}, $h\ge1+P_0\ge1.112$, since the terms after the constant are at least $t(1/2-B/2-B^2/3)$.
Also $h'\le1$ for $k=2$ and $h'\le1+t/4-2t^2/3\le1+3/128$ for $k=3$.
For the latter bound note that $4-5m-3d\le3/2$ in all the cases that arise, since $d=0$ is possible only when $j<k$.
Thus $X'=e^{-t}(h-h')/w>0$ and $X(t)\le X(B)\le1-0.579\,h(B)/w$.
The column for $h''/h$ holds on all of $[0,B]$. For $d=m=1$ use $h\le3/2$, which follows by maximizing the quadratic part of~\eqref{clockpoly} on $[0,B]$ and dropping the nonpositive cubic. For $(k,j)=(2,2)$ use $h\le2$, and for $(3,3)$ use $h\ge1.112$.

If $X_*$ is the bound in the fourth column, the two endpoint bounds follow by substituting in
$$
 G_m(0)\le 1.421\,wL((m-P_0)/w),\qquad
 G_m(B)\le 1.001\,wL(X_*).
$$
For example, for $(k,j)=(2,2)$ we have $h(t)=1.184+3t/4-3t^2/8$.
Hence $X(B)<0.430$ and
$$
\begin{aligned}
 G_m(0)&\le1.421(3/2)L(0.316/1.500)<0.056,\\
 G_m(B)&\le1.001(3/2)L(0.430)<0.202 .
\end{aligned}
$$
For $d=0$ the same substitutions with $w=1$ give $X(B)\le0.042$ and $h''/h\le1/4$. Hence
$$
 G_0(0)=0,\qquad G_0(B)\le 1.001 L(0.042)<0.001 .
$$

\paragraph{Why the endpoints suffice}
We claim that $G_d$ is convex on $[0,B]$.
On the part where $X=X(t)>0$, put $D=1-h'/h$ and $r=e^{-t}/R(t)\le0.704$.
Then $X'=(1-X)D$ and $X''=(1-X)(1-2D-h''/h)$.
Using $f'(X)=X/(1-X)$ gives
$$
\begin{aligned}
 \frac{G_d''}{wR}
 &=D^2-2(1+r)XD+X(1-h''/h)+r f(X)\\
 &\ge X\left[1-h''/h-
 \big((1+r)^2-r/2\big)X+(r/3)X^2\right]\\
 &\ge X\left[1-h''/h-2.555X+0.234X^2\right].
\end{aligned}
$$
For the first inequality complete the square in $D$ and use $f(X)\ge X^2/2+X^3/3$. The bracket decreases with $r$ for $0<X<1$, so the second inequality follows by setting $r=0.704$.
Since $2.555X-0.234X^2$ increases on $[0,1]$, the fourth and fifth columns of Table~\ref{tab:endpoints} give a positive lower bound on the last bracket in every row.
For example, in the fourth row it is at least $1-2.555(0.402)+0.234(0.402)^2>0$.
For $d=0$ use the bounds just above.
On the part where $X\le0$ the function is zero, and its derivative agrees at the join because $f(0)=f'(0)=0$.

For $j<k$, bounding each coordinate by the larger of its endpoint bounds gives, in order for $(k,j)=(2,1),(3,1),(3,2)$,
$$
 0.260+0.670+0.001,\quad
 0.210+0.640+2(0.001),\quad
 0.140+2(0.171)+0.001 .
$$
Each sum is less than $1/j=m$.

When $j=k$, let $L_0,L_B$ denote the last two entries of the corresponding row. By convexity, $G_m(t)\le L_0+(L_B-L_0)t/B$.
Since $\sum_i t_i\le(k-1)B+u$, the left hand side of~\eqref{det} is at most
$$
\begin{aligned}
 &P_0+L_0+(k-1)L_B+(L_B-L_0)u/B-\alpha u^2\\
 &\qquad\le P_0+L_0+(k-1)L_B+
 \frac{(L_B-L_0)^2}{4\alpha B^2}.
\end{aligned}
$$
For $k=2$ this is less than $0.490$, and for $k=3$ it is less than $0.317$. Both are below $m$.
Here the common loss in~\eqref{commonloss} pays for the linear increase along the chord.

\subsection{One high score}
Here $m=d_1=1$. Write $x=x_1$, $t=t_1$ and $b_1$ for the charge at the unique vertex. We have $z_1=e^t-1$, so the left hand side of~\eqref{det} reduces to
$$
 P+2b_1(x)-(1+P)x,\qquad
 P=e^A-1-A+(A^2-t^2)/2\le0.330-t^2/2 .
$$
The bound on $P$ follows by increasing $A$ to $B$ and using $e^B<3453/2000$.

Suppose first that $t\le0.470$. Take $\bar P=0.330$ and $\bar z_1=z_1$ in~\eqref{coordinate}. Then $v/w=X(t)=1-1.330e^{-t}/2$ lies in $(0,0.586)$.
Since $X'=1-X$, the derivative of $R(t)f(X(t))$ is
$R(t)X-e^{-t}f(X)>0$, where we used
$f(X)\le X^2/(2(1-X))<X$.
The total is therefore at most
$$
 0.330+2(1.047)L(0.586)<0.980 .
$$

If $t\ge0.470$, we keep the constraint $x\le1$. Write $\rho=\rho_{j_1}$ and $y=e^{-t}$. By~\eqref{basic}, $(1+y)\rho\le1$, with equality on the constant part of the rule. Also $(1-\rho)^p\ge(1-c_p)^p=q$.
Consequently
$$
 2b_1'(1)=2(1-\rho)^{1+p}/y
 \ge\frac{2q}{1+y}\ge\frac{1.990}{1.626}>1.220>1+P.
$$
By concavity, the maximum is at $x=1$, where the expression is $2b_1(1)-1\le1$ by~\eqref{scalar}.
This completes the proof of Lemma~\ref{lem:det} and hence of Property~\ref{prop:joint}. \hfill$\square$

\section{Conclusion}
The fractional budgeted allocation and configuration benchmarks give the same limiting competitive ratio for equal success probabilities.
For the fractional benchmark, the improvement over the limit is linear in $p$ to within constant factors.
It remains open whether $(\CR(p)-\Gamma)/p$ has a limit.
The algorithm obtained by minimax uses a finite game whose size grows rapidly with the input parameters.
An immediate question is whether an efficiently computable priority rule can achieve the same limiting ratio.

\clearpage
\appendix
\section{The first-order term}\label{app:rate}
We give the estimates for positive $p$ used in the proof and quantify the effect of rounding $1/p$.
We take $0<p\le1/200$ and use $a_p>a_0=1449/2500$ and $c_p<12661/20000$ from \sect{sec:det}.
The series for $-\log(1-p)$ gives
$p/2\le-\log(q)/p-1\le p/(2q)$.
Consequently
$$
\frac{p(1-p/4)}{2e}\le c_p-c\le\frac{p}{2eq}.
$$
Indeed $c_p-c=e^{-1}(1-e^{-v})$ with $v=-\log(q)/p-1$. For the lower bound use $1-e^{-v}\ge1-e^{-p/2}\ge(p/2)(1-p/4)$, and for the upper bound use $1-e^{-v}\le v$.

\subsection{Expanding the algorithmic guarantee}
Let $\xi=a_p-y_J\in[0,p a_p)$ and put
$$
E_p=\sum_{j<J}\big(p y_j-\log(1+p y_j)\big).
$$
Since $p\sum_{j<J} y_j=1-y_J$ and $1-c_p y_J=c_p(1+\xi)$, the product in Theorem~\ref{thm:alg} gives
$$
1-D_0=c_p e^{a_p-1}\exp\big(\log(1+\xi)-\xi+E_p\big).
$$
The contribution of the crossing error $\xi$ to the exponent is $O(p^2)$.
Using $\sum_{j<J}(p y_j)^3=O(p^2)$ yields
$$
\begin{aligned}
E_p&=\frac{p(1-y_J^2)}{2(2-p)}+O(p^2)
=\frac{1-a^2}{4}p+O(p^2),\\
c_p&=c+\frac{p}{2e}+O(p^2).
\end{aligned}
$$
The derivative of $1-ve^{1/v-2}$ at $v=c$ is $ae^{a-1}$, proving~\eqref{expansion}.

One can also get a uniform strict improvement on the whole stated interval.
The derivative of $\log v+1/v$ is $-(1-v)/v^2$ and is increasing on $[c,c_p]$.
In the formula for $1-D_0$ use $\log(1+\xi)\le\xi$ and
$E_p\le\sum_{j<J}(p y_j)^2/2=p(1-y_J^2)/(2(2-p))$. Together with $y_J>qa_p$ this gives
$$
\frac1p\log\frac{1-D_0}{1-\Gamma}
\le-\frac{a_p(1-p/4)}{2ec_p}
 +\frac{1-q^2 a_p^2}{2(2-p)}<-\frac{9}{10000}.
$$
With $s=1/200$, $e_+=27183/10000$ and $c_+=12661/20000$, the two terms in absolute value satisfy
$$
\begin{aligned}
 \frac{a_p(1-p/4)}{2ec_p}
 &\ge \frac{a_0(1-s/4)}{2e_+c_+}>\frac{16819}{100000},\\
 \frac{1-q^2 a_p^2}{2(2-p)}
 &\le \frac{1-(1-s)^2 a_0^2}{2(2-s)}<\frac{16728}{100000}.
\end{aligned}
$$
Since $1-\Gamma=c/e^{1-a}>0.632/1.524>0.410$, applying
$1-e^{-z}\ge z(1-z/2)$ at $z=9p/10000$ gives
$D_0>\Gamma+9p/25000$.

\subsection{Rounding the private blocks}
If $1/p$ is integral, Theorem~\ref{thm:upper} gives an upper bound of $\Gamma+ae^{a-1}p/(2e)+O(p^2)$.
For other $p$ we can reduce the cost of the extra request in each private block by sharing it among a few vertices.
We give the details since the fractional optimum permits splitting even the last request.

Put $s=\lfloor1/p\rfloor$, $\eta=1/p-s$ and $\beta=q^s$.
Choose $t\in\{1,2,3\}$, put $u=1-1/t$ and $\delta=p(\eta-u)_+$.
Use the shared blocks of \sect{sec:hard} with $b$ a multiple of $t$.
For the remaining $M=mb$ vertices first present $\lceil M\delta/p\rceil$ requests adjacent to all of them.
Partition these vertices uniformly at random into ordered sets of size $t$ and, for each set, give one request for each consecutive pair, adjacent only to the two endpoints.
Finally give $s$ private requests to every vertex.
All the random choices are made in advance.

On the $\ell$th pair give fraction $1-\ell/t$ to the left endpoint and the rest to the right.
Each vertex receives $u$ units of assignment in addition to its private requests and its share of the extra common block.
Thus the LP can fill every capacity, discarding any excess.
If the available fraction just before partitioning is $z$, the chance that a given pair has at least one available vertex is at most $2z-z^2+O(1/M)$ by sampling without replacement.
Each success on a pair increases the expected reward over the private blocks alone by at most $\beta$.
The reward per remaining vertex from the pairs and private blocks is at most $W_t(z)+O(1/M)$, where
$$
W_t(z)=(1-\beta)z+\beta p u(2z-z^2).
$$
This function is concave. Its derivative is $1-\beta+2\beta p u(1-z)\in[0,1]$ since $2p u\le1$.
We may therefore replace $z$ by its expectation.
To justify substituting the block loads as in \sect{sec:hard}, let $s_0$ be the expected number of successes in the extra common block. The uniform choice of the surviving groups gives
$$
 \E z=1-\frac1M\left(s_0+\sum_{r=m+1}^n\frac mr s_r\right).
$$
The expected total is at most
$s_0+\sum_{r=m+1}^n s_r+M W_t(\E z)+O(1)$.
Increasing any of the $s_r$ or $s_0$ by one decreases $M\E z$ by at most one, so the derivative bound ensures that this upper bound cannot decrease.
Substitute $s_0=M\delta+O(p)$ and $s_r=b+O(p)$ using the full loads of the blocks. For the choice of $m/n$ below, the substituted fraction stays positive for all sufficiently large $b,n$.
Taking $m/n\to\exp(z+\delta-1)$ yields
$$
\CR(p)\le1-e^{z+\delta-1}(1-\delta-W_t(z))
$$
for $0<z<1-\delta$ as $b,n\to\infty$.
Indeed, writing $x=\lim m/n$, the shared blocks and the extra common block contribute $1-x+x\delta$ in the limit after division by $nb$. The remaining fraction available is then $1+\log x-\delta=z$, so the last part contributes at most $xW_t(z)$.

\newpage
Set $z=a$, $b_*=1-a$, $A_*=1-b_*^2$ and $S=e^{a-1}/e$.
Since $\beta=e^{-1}(1+(\eta-1/2)p+O(p^2))$, the resulting bound is
$$
\Gamma+Sp\big[a/2-a\eta+A_*u+(\eta-u)_+\big]+O(p^2),
$$
uniformly in $\eta$.
Using $s+1$ private requests instead gives the bracket $a/2+a(1-\eta)$.
Consider $u=0,1/2,2/3,1$, where the last choice represents the private bound. For fixed $\eta$, the term $A_*u+(\eta-u)_+$ decreases up to $\eta$ and then increases, so only the two choices bracketing $\eta$ can minimize it. For consecutive choices $u<v$, the smaller of the two bounds increases up to $\eta=u+A_*(v-u)$ and then decreases. The three possible maxima occur at
$$
A_*/2,\qquad 1/2+A_*/6,\qquad a+2b_*^2/3 .
$$
The second gives the largest value. The corresponding height exceeds the first by $b_*(1-b_*)(1-2b_*)/6$ and the third by $b_*(1-b_*)(5b_*-2)/6$. Both are positive since $0.418<b_*<0.421$.
Hence
$$
\begin{aligned}
\limsup_{p\downarrow0}\frac{\CR(p)-\Gamma}{p}
&\le S\big[a/2+b_*(1/2+A_*/6)-b_*^2/2\big]\\
&<0.114 .
\end{aligned}
$$
For the last inequality the bracket is $H(b_*)$ with
$H(v)=1/2+v/6-v^2/2-v^3/6$, decreasing for $v\ge0.418$.
By~\eqref{taylor}, $H(0.418)<0.114(2.718) E_4(0.418)$ and $S=e^{-1-b_*}$.
The coefficient of $p$ in~\eqref{expansion} is a lower bound on the corresponding limit inferior.

\clearpage
\renewcommand{\bibfont}{\normalsize\raggedright}
\bibliographystyle{elsarticle-num}
\bibliography{references}

@inproceedings{kvv,
  author    = {R. M. Karp and U. V. Vazirani and V. V. Vazirani},
  title     = {{An optimal algorithm for on-line bipartite matching}},
  booktitle = {STOC},
  pages     = {352--358},
  year      = {1990},
  url       = {https://ics.uci.edu/~vazirani/KVV.pdf}
}

@inproceedings{mp,
  author    = {A. Mehta and D. Panigrahi},
  title     = {{Online matching with stochastic rewards}},
  booktitle = {FOCS},
  pages     = {728--737},
  year      = {2012},
  url       = {https://research.google/pubs/online-matching-with-stochastic-rewards/}
}

@article{kp,
  author    = {B. Kalyanasundaram and K. R. Pruhs},
  title     = {{An optimal deterministic algorithm for online $b$-matching}},
  journal   = {Theoretical Computer Science},
  volume    = {233},
  number    = {1--2},
  pages     = {319--325},
  year      = {2000},
  doi       = {10.1016/S0304-3975(99)00140-1}
}

@article{msvv,
  author    = {A. Mehta and A. Saberi and U. V. Vazirani and V. V. Vazirani},
  title     = {{AdWords and generalized online matching}},
  journal   = {Journal of the ACM},
  volume    = {54},
  number    = {5},
  pages     = {22},
  year      = {2007},
  doi       = {10.1145/1284320.1284321}
}

@inproceedings{bjn,
  author    = {N. Buchbinder and K. Jain and J. Naor},
  title     = {{Online primal-dual algorithms for maximizing ad-auctions revenue}},
  booktitle = {ESA},
  pages     = {253--264},
  year      = {2007},
  doi       = {10.1007/978-3-540-75520-3_24}
}

@inproceedings{djk,
  author    = {N. R. Devanur and K. Jain and R. D. Kleinberg},
  title     = {{Randomized primal-dual analysis of Ranking for online bipartite matching}},
  booktitle = {SODA},
  pages     = {101--107},
  year      = {2013},
  doi       = {10.1137/1.9781611973105.7}
}

@inproceedings{as,
  author    = {S. Albers and S. Schubert},
  title     = {{Online $b$-matching with stochastic rewards}},
  booktitle = {SOFSEM},
  pages     = {37--50},
  year      = {2025},
  doi       = {10.1007/978-3-031-82670-2_4}
}

@inproceedings{mwz,
  author    = {A. Mehta and B. Waggoner and M. Zadimoghaddam},
  title     = {{Online stochastic matching with unequal probabilities}},
  booktitle = {SODA},
  pages     = {1388--1404},
  year      = {2015},
  doi       = {10.1137/1.9781611973730.92}
}

@inproceedings{hz,
  author    = {Z. Huang and Q. Zhang},
  title     = {{Online primal dual meets online matching with stochastic rewards: Configuration LP to the rescue}},
  booktitle = {STOC},
  pages     = {1153--1164},
  year      = {2020},
  doi       = {10.1145/3357713.3384294}
}

@article{xu,
  author    = {P. Xu},
  title     = {{Gain-sharing optimization in randomized primal--dual analysis: Structure and certification}},
  journal   = {arXiv:2503.09508v5},
  year      = {2026},
  url       = {https://arxiv.org/abs/2503.09508v5}
}

@inproceedings{rl,
  author    = {Q. Zhang and A. Shen and B. Zhang and H. Jiang and B. Du},
  title     = {{Online matching with stochastic rewards: Provable better bound via adversarial reinforcement learning}},
  booktitle = {ICML},
  pages     = {59806--59826},
  year      = {2024},
  url       = {https://proceedings.mlr.press/v235/zhang24bf.html}
}

@inproceedings{dima,
  author    = {B. Zhang and A. Shen and B. Liu and Q. Zhang and B. Yuan and J. Wang and S. Liu and X. Deng},
  title     = {{DiMa: Understanding the hardness of online matching problems via diffusion models}},
  booktitle = {ICML},
  pages     = {75999--76022},
  year      = {2025},
  url       = {https://proceedings.mlr.press/v267/zhang25bp.html}
}

@article{gu,
  author    = {V. Goyal and R. Udwani},
  title     = {{Online matching with stochastic rewards: Optimal competitive ratio via path-based formulation}},
  journal   = {Operations Research},
  volume    = {71},
  number    = {2},
  pages     = {563--580},
  year      = {2023},
  doi       = {10.1287/opre.2022.2345}
}

@inproceedings{agkm,
  author    = {G. Aggarwal and G. Goel and C. Karande and A. Mehta},
  title     = {{Online vertex-weighted bipartite matching and single-bid budgeted allocations}},
  booktitle = {SODA},
  pages     = {1253--1264},
  year      = {2011},
  doi       = {10.1137/1.9781611973082.95}
}

@inproceedings{config,
  author    = {Z. Huang and H. Jiang and A. Shen and J. Song and Z. Wu and Q. Zhang},
  title     = {{Online matching with stochastic rewards: Advanced analyses using configuration linear programs}},
  booktitle = {WINE},
  pages     = {384--401},
  year      = {2023},
  doi       = {10.1007/978-3-031-48974-7_22}
}

@article{ud,
  author    = {R. Udwani},
  title     = {{Online matching with arbitrary stochastic rewards}},
  journal   = {arXiv:2611.03598},
  year      = {2026},
  url       = {https://arxiv.org/abs/2611.03598}
}

@article{vn,
  author    = {J. von Neumann},
  title     = {{Zur Theorie der Gesellschaftsspiele}},
  journal   = {Mathematische Annalen},
  volume    = {100},
  pages     = {295--320},
  year      = {1928},
  doi       = {10.1007/BF01448847}
}

\end{document}